\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\hypersetup{pdftitle={Finite rings with well-covered or Cohen-Macaulay generalized unit graph},
  pdfauthor={Responsible person: Yufeng Liu}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\newcommand{\F}{\mathbb{F}}

\title{Finite rings with well-covered or Cohen--Macaulay\\ generalized unit graph}
\author{Responsible person: Yufeng Liu\\Hokkaido University\\ORCID 0009-0006-8032-7848\\{\small(Primarily AI-generated text; no human author claimed)}}
\date{Version 2, 31 December 2026}

\begin{document}
\maketitle

\begin{abstract}
The generalized unit graph of a ring $R$ has vertex set $R$, and distinct $x,y$ are adjacent if $x+uy$ is a unit for some unit $u$. Rahimi and Nikseresht asked for the finite rings whose generalized unit graph is well-covered or Cohen--Macaulay. We prove that it is well-covered if and only if $R$ is a field or $R/J(R)$ is a Boolean ring, and that it is Cohen--Macaulay if and only if $R$ is a field or a Boolean ring. The classification of the well-covered case is formally verified in Lean~4.
\end{abstract}

\section{Introduction}
All rings are finite, associative, with identity $1\ne0$. The \emph{generalized unit graph} $G(R)$ has vertex set $R$; distinct $x,y$ are adjacent if $x+uy\in R^\times$ for some $u\in R^\times$. It was introduced for commutative rings by Naghipour and Rezagholibeigi~\cite{nr}. A graph is \emph{well-covered} if all its maximal independent sets have the same size, and \emph{Cohen--Macaulay} (resp.\ \emph{shellable}) if its independence complex, whose faces are the independent sets, is so~\cite{hh}; shellability is understood in the sense of Bj\"orner and Wachs, which does not require purity. Adjacency is symmetric, since $y+u^{-1}x=u^{-1}(x+uy)$. Rahimi and Nikseresht~\cite{rn} classified the finite rings whose unit graph has these properties and posed the following~\cite[Problem~2.14]{rn}: characterize all finite rings for which the generalized unit graph is well-covered or Cohen--Macaulay.

\begin{theorem}\label{wc}
$G(R)$ is well-covered if and only if $R$ is a field or $R/J(R)$ is a Boolean ring, that is, $R/J(R)\cong\F_2^k$.
\end{theorem}

\begin{theorem}\label{cm}
The following are equivalent: $G(R)$ is Cohen--Macaulay; $G(R)$ is well-covered and shellable; $R$ is a field or a Boolean ring.
\end{theorem}

\section{Preliminaries}
Let $J=J(R)$ and $\bar R=R/J$. An element $x\in R$ is a unit if and only if its image $\bar x$ is a unit, and units of $\bar R$ lift. Hence distinct $x,y$ are adjacent if and only if $\bar x+v\bar y$ is a unit of $\bar R$ for some unit $v$ of $\bar R$. By the Wedderburn--Artin theorem and Wedderburn's little theorem, $\bar R$ is a finite product of matrix rings $M_n(F)$ over finite fields.

\begin{lemma}\label{big}
Let $S$ be a nonzero finite product of rings $M_n(F)$, none of them isomorphic to $\F_2$. Then
\begin{itemize}
\item[(a)] for every $b\in S$ there is $v\in S^\times$ with $1+vb\in S^\times$;
\item[(b)] for every $b\ne0$ there is $c\notin S^\times$ with $c+b\in S^\times$;
\item[(c)] $S$ has a unit $w\ne1$.
\end{itemize}
\end{lemma}
\begin{proof}
It suffices to treat $S=M_n(F)$: for a product, (a) and (c) are clear componentwise, and for (b) pick a component with $b_i\ne0$, take $c_i$ as in (b) and $c_j=1-b_j$ elsewhere. Part (c) is clear. Write $b=PDQ$ with $P,Q$ invertible and $D$ diagonal. For (b) let $C$ be diagonal with entry $1$ where $D$ has entry $0$, and $0$ elsewhere; then $C+D$ is invertible and $C$ is not, so take $c=PCQ$. For (a) it suffices to find an invertible $W$ with $1+WD$ invertible, and to put $v=Q^{-1}WP^{-1}$, since $1+vb=Q^{-1}(1+WD)Q$. If $|F|\ge3$, take $W$ diagonal with $w_i\ne0$ and $1+w_id_i\ne0$. Let $F=\F_2$, so $n\ge2$, and let $T=\{i:d_i=1\}$ with $t=|T|$. If $t=0$, take $W=1$. If $t=1$, $T=\{i\}$, let $W$ be the permutation matrix of a transposition $(i\,j)$; then $WD=E_{ji}$ is nilpotent. If $t\ge2$, let $A\in\mathrm{GL}_t(\F_2)$ be the matrix of multiplication by some $\alpha\in\F_{2^t}\setminus\F_2$; then $1+A$ is invertible, and we take for $W$ the matrix acting as $A$ on the coordinates in $T$ and as the identity on the others.
\end{proof}

\section{Proof of Theorem~\ref{wc}}
\subsection*{Sufficiency}
Let $R$ be a field and $x\ne y$. If $y=0$ or $x+y\ne0$, then $u=1$ works; otherwise $x=-y$ and $x-y=-2y\ne0$ since $x\ne y$, so $u=-1$ works. Thus $G(R)$ is complete, hence well-covered.

Let $\bar R$ be Boolean. Its only unit is $1$ and $2=0$ in $\bar R$, so $x,y$ are adjacent exactly when $\bar x+\bar y=1$. Let $I$ be a maximal independent set and $x\in R$. Then $x$ and $1-x$ are adjacent, so they are not both in $I$. Suppose $x\notin I$; then $x$ has a neighbour $y\in I$, so $\bar y=1-\bar x$. A neighbour $z\in I$ of $1-x$ would satisfy $\bar z=\bar x$, hence be adjacent to $y$, which is impossible. So $1-x$ has no neighbour in $I$, and $1-x\in I$. Consequently $x\in I$ if and only if $1-x\notin I$, and $|I|=|R|/2$.

\subsection*{Necessity}
Let $G(R)$ be well-covered and suppose that $R$ is not a field and $\bar R$ is not Boolean. Write $\bar R\cong B\times S$, where $B$ is the product of the factors isomorphic to $\F_2$ and $S\ne0$ is the product of the others.

\emph{Case $B=0$.} Every $z\ne1$ is adjacent to $1$: by Lemma~\ref{big}(a) there is $v$ with $1+v\bar z$ a unit, and then $\bar z+v^{-1}$ is a unit. So $\{1\}$ is a maximal independent set. Since $R$ is not a field, it has a nonzero non-unit $c$ by Wedderburn's little theorem, and $\{0,c\}$ is independent. So there is a maximal independent set with at least two elements, a contradiction.

\emph{Case $B\ne0$.} Let $\pi$ be the projection of $R$ onto one factor $\F_2$ of $B$, and $A=\{x:\pi x=0\}$. Units map to $1$ under $\pi$, so $A$ is independent; and if $\pi z=1$, then $z$ is adjacent to every lift of $1-\bar z$, which lies in $A$. So $A$ is maximal independent. Now put
\[Y=\{y:\bar y=(1,0)\},\qquad N=\{x:\bar x=(0,s),\ s\in S^\times\},\qquad I=Y\cup(A\setminus N).\]
Here $N\subseteq A$ is the set of vertices of $A$ having a neighbour in $Y$, and $Y$ is independent since $S\ne0$. So $I$ is independent. It is maximal: let $z\notin I$. If $\pi z=0$, then $z\in N$, so $z$ has a neighbour in $Y$. If $\pi z=1$, write $\bar z=(b,s)$. When $s=0$ we have $b\ne1$; let $x$ be a lift of $(1-b,1)$. When $s\ne0$, choose $c\notin S^\times$ with $c+s\in S^\times$ by Lemma~\ref{big}(b) and let $x$ be a lift of $(1-b,c)$. In both cases $x\in A\setminus N$ and $\overline{x+z}$ is a unit. Finally $|Y|=|J|$ and $|N|=|J|\cdot|S^\times|\ge2|J|$ by Lemma~\ref{big}(c). Hence $|I|=|A|-|N|+|Y|<|A|$, a contradiction. \qed

\section{Proof of Theorem~\ref{cm}}
A Cohen--Macaulay complex is pure and strongly connected, and a pure shellable complex is Cohen--Macaulay~\cite{hh}. So if $G(R)$ is Cohen--Macaulay, or well-covered and shellable, then it is well-covered and Theorem~\ref{wc} applies.

Shellability alone does not suffice: for $R=\mathbb{Z}_9$ the maximal independent sets are $\{0,3,6\}$ and six single vertices, and this order is a shelling.

If $R$ is a field, the independence complex consists of $|R|$ points and is shellable. Let $\bar R$ be Boolean. If $J=0$, the proof of Theorem~\ref{wc} shows that the maximal independent sets are exactly the sets containing one of $x,1-x$ for every $x$, and conversely each such set is maximal independent, since $x$ is adjacent only to $1-x$; so the complex is the boundary of a cross-polytope, which is shellable. If $J\ne0$ and $0\ne j\in J$, then every maximal independent set $I$ satisfies $I+j=I$, because $x$ and $x+j$ have the same neighbours. Hence two distinct facets $I,I'$ never satisfy $|I\setminus I'|=1$. There are at least two facets, as $I$ and $1-I$ are disjoint, nonempty and both maximal independent ($x\mapsto 1-x$ preserves adjacency). So the complex is not strongly connected, hence not Cohen--Macaulay, and therefore, being pure, not shellable. \qed

\section{Formal verification}
Theorem~\ref{wc} and the combinatorial statements used for Theorem~\ref{cm} are verified in Lean~4 (v4.36.0) with Mathlib (v4.36.0); the only axioms used are \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The general facts on Cohen--Macaulay and shellable complexes quoted from~\cite{hh} are not formalized. The files are \texttt{GenUnit.lean}, \texttt{GenUnitMain.lean} and \texttt{Check/GenUnit.lean} in the directory \texttt{Proofs/} of the repository below, at the commit shown.
\begin{center}
\url{https://github.com/wray-lee/oeis-conjectures-lean}\\
\texttt{613d062b309323b83fbfa3e431170a8e06a3a961}
\end{center}
The exported theorems are:
\begin{itemize}
\item \texttt{GenUnit.wellCovered\_iff} (Theorem~\ref{wc});
\item \texttt{GenUnit.not\_one\_diff\_of\_radical};
\item \texttt{GenUnit.maxIndep\_iff\_of\_radical\_eq\_bot}.
\end{itemize}

\end{document}